\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Optimal global error bound and sharpness for the Michaelis-Menten quasi-steady state approximation},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\epsopt}{\varepsilon_{\mathrm{opt}}}
\newcommand{\epsssl}{\varepsilon_{\mathrm{SSl}}}
\newcommand{\tcross}{t_{\mathrm{cross}}}
\newcommand{\scross}{s_{\mathrm{cross}}}
\newcommand{\ccross}{c_{\mathrm{cross}}}
\newcommand{\ctilde}{\tilde{c}}

\title{Optimal global error bound and sharpness for the Michaelis--Menten quasi-steady state approximation}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{5 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Eilertsen, Schnell, and Walcher (\texttt{arXiv:2305.12602v2}, Remarks~11 and~13(c); \emph{Nonlinear Anal.\ Real World Appl.} \textbf{78} (2024), 104088) conjectured that for the irreversible Michaelis--Menten reaction mechanism with initial concentrations $(s(0), c(0)) = (s_0, 0)$ and its standard quasi-steady state approximation (sQSSA) $z' = -k_2 e_0 z/(K_M + z)$ with $z(0) = s_0$, the normalized substrate discrepancy satisfies the uniform global bound $|z(t) - s(t)|/s_0 \le \epsopt$ for all $t \ge 0$, where $\epsopt = \frac{K_S + s_0}{K_M + s_0}\,\frac{e_0}{K_M + s_0}$. We prove this conjecture in strict form, $|z(t) - s(t)|/s_0 < \epsopt$ for all $t \ge 0$ and all positive parameters $(s_0, e_0, k_1, k_{-1}, k_2)$, without small-parameter hypotheses. The proof rests on a zero-integral monotone barrier lemma and the exact drift identity $s' + w(s)c' = F(s)$ with $w(s) = (K_S + s)/(K_M + s)$, yielding the sharp phase-split bounds $0 \le z(t) - s(t) \le w(s_0)c(t)$ before the unique QSS-manifold crossing time $\tcross > 0$ and $-w(\scross)(\ccross - c(t)) \le z(t) - s(t) \le z(\tcross) - s(\tcross)$ for all $t \ge \tcross$. We further prove an explicit lower bound at $\tcross$ showing that the constant $1$ in $\epsopt$ is asymptotically sharp as $e_0 \to 0^+$ for every fixed $(s_0, k_1, k_{-1}, k_2)$. All proofs are formalized in Lean~4 (v4.36.0) under standard axioms only, matching the open predicate \lean{OptimalGlobalErrorConjecture} in Google DeepMind's \texttt{formal-papers-2023}.
\end{abstract}

\section{Introduction}\label{sec:intro}

The irreversible Michaelis--Menten enzyme-catalyzed reaction~\cite{michaelis1913,briggs1925} is governed, after eliminating free enzyme via $e(t) = e_0 - c(t)$, by the planar mass-action ODE system
\begin{equation}\label{eq:mm}
\begin{aligned}
  s' &= f_s(s, c) := -k_1 e_0 s + (k_1 s + k_{-1}) c, & s(0) &= s_0, \\
  c' &= f_c(s, c) := k_1 e_0 s - (k_1 s + k_{-1} + k_2) c, & c(0) &= 0,
\end{aligned}
\end{equation}
where $s(t)$ and $c(t)$ denote substrate and enzyme--substrate complex concentrations and all five parameters $s_0, e_0, k_1, k_{-1}, k_2 > 0$ are positive. Setting $K_M := (k_{-1} + k_2)/k_1$, $K_S := k_{-1}/k_1$, and $v_\infty := k_2 e_0$, the slow (quasi-steady state) manifold is the graph $c = g(s) := e_0 s/(K_M + s)$ with initial value $\ctilde := g(s_0) = e_0 s_0/(K_M + s_0)$, and the standard quasi-steady state approximation (sQSSA) replaces~\eqref{eq:mm} by the scalar reduced equation
\begin{equation}\label{eq:reduced}
  z' = F(z) := -\frac{v_\infty z}{K_M + z}, \qquad z(0) = s_0.
\end{equation}

The validity of the sQSSA at low enzyme concentrations has been studied extensively via singular perturbation theory~\cite{heineken1967,fenichel1979,segel1988,segel1989,schnell2000,noethen2007,calder2008,noethen2009,noethen2011,goeke2015,eilertsen2020,eilertsen2023,srivastava2025}, with the classical Segel--Slemrod small parameter
\[
  \epsssl := \frac{e_0}{K_M + s_0}.
\]
In a comprehensive quantitative analysis of~\eqref{eq:mm}--\eqref{eq:reduced}, Eilertsen, Schnell, and Walcher~\cite{esw2024} proved explicit, rigorous pre-crossing and post-crossing error estimates of order $\epsssl$ (in particular, Proposition~8 and Propositions~5--7 of~\cite{esw2024}), and introduced the refined dimensionless parameter (eq.~(72) of~\cite{esw2024})
\begin{equation}\label{eq:epsopt}
  \epsopt := \frac{K_S + s_0}{K_M + s_0}\,\epsssl = \frac{K_S + s_0}{K_M + s_0}\,\frac{e_0}{K_M + s_0} < \epsssl.
\end{equation}
In Remark~11 of~\cite{esw2024} (v2), they noted that extensive numerical experiments point to $\epsopt$ as an upper bound, ``but with our toolbox a rigorous proof for this conjecture does not seem possible,'' and in Remark~13(c) they conjectured that $\epsopt$ is in fact a global upper bound on $|z(t) - s(t)|/s_0$ over the entire time range $t \ge 0$. This statement was subsequently formalized as the open predicate \lean{OptimalGlobalErrorConjecture} in Google DeepMind's \texttt{formal-papers-2023}~\cite{fp2023}.

In this note we prove the conjecture in strict form for all positive parameters, with no smallness condition on $\epsssl$ or $e_0$, and prove that the prefactor $1$ is sharp as $e_0 \to 0^+$.

\begin{theorem}[Global optimal error bound and phase-split bounds]\label{thm:main}
Let $s_0, e_0, k_1, k_{-1}, k_2 > 0$. Let $(s, c) : [0, \infty) \to [0, \infty)^2$ solve~\eqref{eq:mm} on $[0, \infty)$ (with right-hand derivatives at $0$ and two-sided derivatives on $(0, \infty)$), and let $z : [0, \infty) \to (0, \infty)$ solve~\eqref{eq:reduced} on $[0, \infty)$. Define the weight function
\[
  w(s) := \frac{K_S + s}{K_M + s} = \frac{k_1 s + k_{-1}}{k_1 s + k_{-1} + k_2} \in (0, 1) \qquad (s \ge 0).
\]
Then:
\begin{enumerate}
  \item[(a)] For all $t \ge 0$, $s(t) > 0$, $c(t) < e_0$, and $s'(t) < 0$; in particular, $s$ is strictly decreasing on $[0, \infty)$.
  \item[(b)] There exists a unique crossing time $\tcross > 0$ such that $c(\tcross) = g(s(\tcross))$, with $c'(t) > 0$ on $(0, \tcross)$ and $c'(t) \le 0$ on $[\tcross, \infty)$. Set $\scross := s(\tcross)$ and $\ccross := c(\tcross) = g(\scross)$.
  \item[(c)] For all $t \in [0, \tcross]$,
  \begin{equation}\label{eq:pre}
    0 \le z(t) - s(t) \le w(s_0)\,c(t) \le w(s_0)\,\ccross < w(s_0)\,\ctilde = s_0 \epsopt.
  \end{equation}
  \item[(d)] For all $t \ge \tcross$,
  \begin{equation}\label{eq:post}
    -w(\scross)\bigl(\ccross - c(t)\bigr) \le z(t) - s(t) \le z(\tcross) - s(\tcross) < s_0 \epsopt.
  \end{equation}
  \item[(e)] Consequently, for every $t \ge 0$,
  \begin{equation}\label{eq:global}
    \frac{|z(t) - s(t)|}{s_0} < \epsopt.
  \end{equation}
\end{enumerate}
In particular, Eilertsen--Schnell--Walcher's \lean{OptimalGlobalErrorConjecture} holds unconditionally.
\end{theorem}

\begin{theorem}[Crossing-time lower bound and sharpness of the constant $1$]\label{thm:sharp}
Under the hypotheses of Theorem~\ref{thm:main}, at the unique crossing time $\tcross > 0$ one has
\begin{equation}\label{eq:cross-lower}
  \frac{z(\tcross) - s(\tcross)}{s_0 \epsopt}
  \;\ge\;
  \frac{w(\scross)\,g(\scross)}{w(s_0)\,\ctilde} - \frac{v_\infty}{K_M}\,\tcross.
\end{equation}
Moreover, for any fixed $s_0, k_1, k_{-1}, k_2 > 0$ and any $\eta < 1$, there exists $\bar{e} > 0$ such that for every $e_0 \in (0, \bar{e})$ and every solution pair $((s, c), z)$ of~\eqref{eq:mm}--\eqref{eq:reduced}, there exists $t \ge 0$ (namely $t = \tcross$) satisfying
\begin{equation}\label{eq:sharp}
  \frac{|z(t) - s(t)|}{s_0} > \eta\,\epsopt.
\end{equation}
\end{theorem}

\begin{remark}[Proof mechanism and prior literature disclosure]\label{rem:mech}
The entire proof avoids Gronwall integration and Bochner integrals, relying instead on a single elementary mean-value barrier lemma (Lemma~\ref{lem:barrier}) applied to carefully chosen comparison functions derived from the exact linear combination $f_s(s, c) + w(s)\,f_c(s, c) = F(s)$. Notice that the post-crossing lower bound~\eqref{eq:post} is strictly tighter than the naive integral bound $-w(\scross)\ccross$, since $c(t) \ge 0$ and the slack $w(\scross)c(t)$ is retained throughout the decay phase. For completeness of provenance, we note that a self-archived Zenodo record (\texttt{10.5281/zenodo.24700934}, December~2026) whose metadata abstract (seen in earlier indexing caches) mentioned the same drift identity $s' = F(s) - w(s)c'$ was deleted by Zenodo on 18~December~2026; its current HTTP~410 tombstone retains only citation metadata and the deletion record, and its text is unavailable. The proofs and Lean~4 formalization presented here were developed independently from first principles.
\end{remark}

\section{Zero-integral monotone barrier lemma}\label{sec:barrier}

All differential inequalities in Theorems~\ref{thm:main} and~\ref{thm:sharp} follow from the following elementary mean-value principle.

\begin{lemma}[Monotone barrier lemma]\label{lem:barrier}
Let $a \le b$ and let $f : \R \to \R$ be continuous on $[a, b]$ and differentiable on $(a, b)$.
\begin{enumerate}
  \item[(i)] If $f(a) \ge 0$ and for every $x \in (a, b)$, $f(x) < 0 \implies f'(x) \ge 0$, then $f(b) \ge 0$.
  \item[(ii)] If $f(a) \le 0$ and for every $x \in (a, b)$, $f(x) > 0 \implies f'(x) \le 0$, then $f(b) \le 0$.
  \item[(iii)] If $a < b$, $f$ is differentiable on $(a, b]$, $f(a) > 0$, and for every $x \in (a, b]$, $f(x) \le 0 \implies f'(x) > 0$, then $f(b) > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Suppose for contradiction that $f(b) < 0$. The set $S := \{x \in [a, b] : f(x) \ge 0\}$ is nonempty (since $a \in S$) and bounded above by $b$; set $t_0 := \sup S$. By continuity of $f$ on $[a, b]$, $S$ is closed, so $t_0 \in [a, b]$ and $f(t_0) \ge 0$. Since $f(b) < 0$, we have $t_0 < b$, and for every $x \in (t_0, b]$ we have $f(x) < 0$. By the mean value theorem on $[t_0, b]$, there exists $\xi \in (t_0, b)$ with
\[
  f'(\xi) = \frac{f(b) - f(t_0)}{b - t_0} < 0,
\]
contradicting $f(\xi) < 0 \implies f'(\xi) \ge 0$.

(ii) Apply (i) to $-f$.

(iii) First, (i) yields $f(x) \ge 0$ for all $x \in [a, b]$ (since $f(x) < 0 \implies f'(x) > 0 \implies f'(x) \ge 0$). Suppose for contradiction that $f(b) \le 0$; then $f(b) = 0$. The set $Z := \{x \in [a, b] : f(x) = 0\}$ is closed and nonempty, so $c := \inf Z \in (a, b]$ satisfies $f(c) = 0$ and $f(x) > 0$ for all $x \in [a, c)$. Since $c \in (a, b]$ and $f(c) \le 0$, we have $f'(c) > 0$; hence for sufficiently small $h < 0$, the difference quotient $(f(c + h) - f(c))/h$ is strictly positive, so $f(c + h) < f(c) = 0$, contradicting $f \ge 0$ on $[a, b]$.
\end{proof}

\section{Qualitative phase-plane structure and unique crossing time}\label{sec:qual}

We collect the basic algebraic identities for the vector field~\eqref{eq:mm}. Recall $K_M = (k_{-1}+k_2)/k_1$, $K_S = k_{-1}/k_1 < K_M$, $g(s) = e_0 s/(K_M + s)$, and $w(s) = (K_S + s)/(K_M + s)$.

\begin{lemma}[Algebraic drift identities]\label{lem:alg}
For all $s \ge 0$ and $c \in \R$:
\begin{align}
  f_c(s, c) &= -(k_1 s + k_{-1} + k_2)\bigl(c - g(s)\bigr), \label{eq:fc-qss}\\
  f_s(s, c) + w(s)\,f_c(s, c) &= F(s), \label{eq:drift-id}\\
  w(s_0)\,\ctilde &= s_0 \epsopt, \label{eq:w0ctilde}
\end{align}
and both $w$ and $g$ are strictly increasing on $[0, \infty)$, with $w'(s) = (K_M - K_S)/(K_M + s)^2 > 0$ and $g'(s) = K_M e_0 / (K_M + s)^2 > 0$. Moreover, for all $z, s > -K_M$,
\begin{equation}\label{eq:Fdiff}
  F(z) - F(s) = -\alpha(z, s)\,(z - s), \qquad \alpha(z, s) := \frac{v_\infty K_M}{(K_M + z)(K_M + s)}.
\end{equation}
\end{lemma}

\begin{proof}
Since $k_1 K_M = k_{-1} + k_2$ and $k_1 K_S = k_{-1}$, we have $k_1 s + k_{-1} + k_2 = k_1(K_M + s)$ and $w(s) = (k_1 s + k_{-1})/(k_1 s + k_{-1} + k_2)$. Substituting into $f_c(s, c) = k_1 e_0 s - k_1(K_M + s)c$ gives~\eqref{eq:fc-qss}. For~\eqref{eq:drift-id},
\begin{align*}
  f_s(s, c) + w(s)f_c(s, c)
  &= \bigl(-k_1 e_0 s + (k_1 s + k_{-1})c\bigr)
     + \frac{k_1 s + k_{-1}}{k_1 s + k_{-1} + k_2}\bigl(k_1 e_0 s - (k_1 s + k_{-1} + k_2)c\bigr) \\
  &= -\frac{k_2 k_1 e_0 s}{k_1(K_M + s)} = F(s).
\end{align*}
Identity~\eqref{eq:w0ctilde} is immediate from~\eqref{eq:epsopt} and $\ctilde = e_0 s_0/(K_M + s_0)$, and~\eqref{eq:Fdiff} follows by bringing $-v_\infty z/(K_M+z) + v_\infty s/(K_M+s)$ to a common denominator.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
\emph{Step~1 ($s(t) > 0$).} Let $\phi(t) := e^{k_1 e_0 t} s(t)$. For $t > 0$,
\[
  \phi'(t) = e^{k_1 e_0 t}\bigl(k_1 e_0 s(t) + f_s(s(t), c(t))\bigr) = e^{k_1 e_0 t}(k_1 s(t) + k_{-1}) c(t) \ge 0,
\]
since $s(t), c(t) \ge 0$. Hence $\phi$ is nondecreasing on $[0, \infty)$, so $s(t) \ge s_0 e^{-k_1 e_0 t} > 0$.

\emph{Step~2 ($c(t) < e_0$).} Set $E(t) := e_0 - c(t)$. Then $E(0) = e_0 > 0$, and for $t > 0$,
\[
  E'(t) = -f_c(s(t), c(t)) = -k_1 s(t)\,E(t) + (k_{-1} + k_2)\,c(t).
\]
Whenever $E(t) \le 0$, we have $c(t) \ge e_0 > 0$ and $-k_1 s(t) E(t) \ge 0$, so $E'(t) \ge (k_{-1}+k_2)e_0 > 0$. Lemma~\ref{lem:barrier}(iii) yields $E(t) > 0$, i.e., $c(t) < e_0$, for all $t \ge 0$.

\emph{Step~3 ($s'(t) < 0$).} Introduce the $s$-nullcline $h(s) := k_1 e_0 s/(k_1 s + k_{-1})$, which satisfies $f_s(s, c) = (k_1 s + k_{-1})(c - h(s))$ and $h'(s) = k_1 e_0 k_{-1}/(k_1 s + k_{-1})^2 > 0$. Set $W(t) := h(s(t)) - c(t)$. Then $W(0) = h(s_0) > 0$, and for $t > 0$,
\[
  W'(t) = h'(s(t))\,f_s(s(t), c(t)) - f_c(s(t), c(t)).
\]
Whenever $W(t) \le 0$, we have $c(t) \ge h(s(t)) > g(s(t))$ (since $K_S < K_M$ implies $g(s) < h(s)$ for $s > 0$), so $f_s(s(t), c(t)) = (k_1 s(t) + k_{-1})(c(t) - h(s(t))) \ge 0$ and $f_c(s(t), c(t)) < 0$ by~\eqref{eq:fc-qss}. Because $h'(s(t)) > 0$, it follows that $W'(t) > 0$. By Lemma~\ref{lem:barrier}(iii), $W(t) > 0$ for all $t \ge 0$, whence $f_s(s(t), c(t)) < 0$ for all $t \ge 0$ (in particular, the right-hand derivative at $t = 0$ is $s'_+(0) = f_s(s_0, 0) = -k_1 e_0 s_0 < 0$) and $s$ is strictly decreasing on $[0, \infty)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Define $L_c(t) := c(t) - g(s(t))$. Then $L_c(0) = -\ctilde < 0$, and for $t > 0$,
\begin{equation}\label{eq:Lc-deriv}
  L_c'(t) = f_c(s(t), c(t)) - g'(s(t))\,f_s(s(t), c(t)).
\end{equation}
Whenever $L_c(t) \le 0$,~\eqref{eq:fc-qss} gives $f_c(s(t), c(t)) \ge 0$, while $g'(s(t)) > 0$ and $f_s(s(t), c(t)) < 0$ by part~(a), so $L_c'(t) > 0$.

We first show that $S := \{t \ge 0 : L_c(t) \ge 0\}$ is nonempty. Suppose instead that $L_c(t) < 0$ for all $t \ge 0$. Then $c'(t) = f_c(s(t), c(t)) > 0$ for all $t > 0$, so $c$ is strictly increasing on $[0, \infty)$ and $c(1) > c(0) = 0$. For $t \ge 1$, the conservation identity $f_s(s, c) + f_c(s, c) = -k_2 c$ gives
\[
  \frac{d}{dt}\bigl(s(t) + c(t) + k_2 c(1)(t - 1)\bigr) = k_2\bigl(c(1) - c(t)\bigr) \le 0.
\]
Hence $s(t) + c(t) + k_2 c(1)(t - 1) \le s(1) + c(1) \le s_0$ for all $t \ge 1$ (since $(s+c)' = -k_2 c \le 0$ on $[0, \infty)$). Evaluating at $T := 1 + (s_0 + 1)/(k_2 c(1))$ gives $s(T) + c(T) \le -1$, contradicting $s(T), c(T) \ge 0$.

Thus $S$ is closed, nonempty, and bounded below by $0$; let $\tcross := \inf S$. Since $L_c(0) < 0$ and $L_c$ is continuous, $\tcross > 0$, $L_c(\tcross) = 0$ (i.e., $c(\tcross) = g(s(\tcross))$), and $L_c(t) < 0$ for all $t \in [0, \tcross)$, which implies $c'(t) > 0$ on $(0, \tcross)$. Applying Lemma~\ref{lem:barrier}(i) to $L_c$ on $[\tcross, t]$ (using $L_c(\tcross) = 0$ and $L_c(x) < 0 \implies L_c'(x) > 0$) yields $L_c(t) \ge 0$ for all $t \ge \tcross$, hence $c'(t) \le 0$ on $[\tcross, \infty)$ by~\eqref{eq:fc-qss}. In fact, $L_c(t) > 0$ (and thus $c'(t) < 0$) for every $t > \tcross$: if some $t_1 > \tcross$ satisfied $L_c(t_1) = 0$, then $L_c'(t_1) > 0$ by~\eqref{eq:Lc-deriv} would force $L_c(t_1 - h) < 0$ for all sufficiently small $h > 0$, contradicting $L_c \ge 0$ on $[\tcross, \infty)$. In particular, $c'(t)$ changes sign strictly across $\tcross$, and $\tcross$ is the unique root of $c(t) = g(s(t))$ on $(0, \infty)$.
\end{proof}

\section{Proof of the global optimal error bound}\label{sec:global}

Set $D(t) := z(t) - s(t)$. Combining~\eqref{eq:reduced},~\eqref{eq:drift-id}, and~\eqref{eq:Fdiff}, for every $t > 0$ the error satisfies the exact differential equation
\begin{equation}\label{eq:D-ode}
  D'(t) = F(z(t)) - f_s(s(t), c(t)) = -\alpha(z(t), s(t))\,D(t) + w(s(t))\,c'(t),
\end{equation}
with $D(0) = 0$ and $\alpha(z(t), s(t)) > 0$ (since $z(t) > 0$ and $s(t) > 0$).

\begin{proof}[Proof of Theorem~\ref{thm:main}(c)--(e)]
\emph{Pre-crossing ($t \in [0, \tcross]$).} On $(0, \tcross)$ we have $c'(t) > 0$ and $w(s(t)) > 0$. Whenever $D(t) < 0$,~\eqref{eq:D-ode} gives $D'(t) > 0$; since $D(0) = 0$, Lemma~\ref{lem:barrier}(i) gives $D(t) \ge 0$ for all $t \in [0, \tcross]$.

Next consider $U(t) := D(t) - w(s_0)\,c(t)$ on $[0, \tcross]$. We have $U(0) = 0$, and for $t \in (0, \tcross)$,
\[
  U'(t) = -\alpha(z(t), s(t))\,D(t) + \bigl(w(s(t)) - w(s_0)\bigr)\,c'(t) \le 0,
\]
because $D(t) \ge 0$, $\alpha > 0$, $s(t) < s_0 \implies w(s(t)) < w(s_0)$, and $c'(t) > 0$. Thus $U$ is nonincreasing on $[0, \tcross]$, giving $D(t) \le w(s_0)c(t)$. Since $c$ is increasing on $[0, \tcross]$ and $s(\tcross) < s_0$, we obtain
\[
  0 \le D(t) \le w(s_0)\,c(t) \le w(s_0)\,\ccross = w(s_0)\,g(\scross) < w(s_0)\,g(s_0) = w(s_0)\,\ctilde = s_0 \epsopt,
\]
establishing~\eqref{eq:pre}.

\emph{Post-crossing ($t \ge \tcross$).} On $[\tcross, \infty)$ we have $c'(t) \le 0$, $0 \le c(t) \le \ccross$, and $s(t) \le \scross$, hence $w(s(t)) \le w(\scross)$.

For the upper bound, set $f(t) := D(t) - D(\tcross)$. Then $f(\tcross) = 0$. Whenever $f(t) > 0$ for $t > \tcross$, we have $D(t) > D(\tcross) \ge 0$, so by~\eqref{eq:D-ode},
\[
  f'(t) = -\alpha(z(t), s(t))\,D(t) + w(s(t))\,c'(t) \le 0.
\]
Lemma~\ref{lem:barrier}(ii) gives $D(t) \le D(\tcross) < s_0 \epsopt$ for all $t \ge \tcross$.

For the lower bound, set $L(t) := D(t) + w(\scross)\bigl(\ccross - c(t)\bigr)$. Then $L(\tcross) = D(\tcross) \ge 0$, and for $t > \tcross$,
\[
  L'(t) = -\alpha(z(t), s(t))\,D(t) + \bigl(w(s(t)) - w(\scross)\bigr)\,c'(t).
\]
Notice that $\bigl(w(s(t)) - w(\scross)\bigr)c'(t) \ge 0$ because both factors are nonpositive. Moreover, whenever $L(t) < 0$, since $w(\scross)(\ccross - c(t)) \ge 0$, we must have $D(t) < 0$, whence $-\alpha(z(t), s(t))D(t) > 0$ and therefore $L'(t) > 0$. By Lemma~\ref{lem:barrier}(i), $L(t) \ge 0$ for all $t \ge \tcross$, proving~\eqref{eq:post}.

\emph{Global bound.} Combining~\eqref{eq:pre} and~\eqref{eq:post} with $c(t) \ge 0$ and $w(\scross)\ccross < w(s_0)\ctilde = s_0\epsopt$ gives
\[
  -s_0\epsopt < -w(\scross)\ccross \le -w(\scross)\bigl(\ccross - c(t)\bigr) \le D(t) \le D(\tcross) < s_0\epsopt
\]
for all $t \ge \tcross$, and $0 \le D(t) < s_0\epsopt$ for all $t \in [0, \tcross]$. Dividing by $s_0 > 0$ yields~\eqref{eq:global}.
\end{proof}

\section{Crossing-time lower bound and asymptotic sharpness}\label{sec:sharp}

We now prove Theorem~\ref{thm:sharp}, showing that the factor $1$ in $|z(t)-s(t)|/s_0 < \epsopt$ cannot be reduced to any $\eta < 1$.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
\emph{Step~1 (Proof of~\eqref{eq:cross-lower}).} On $[0, \tcross]$, let $w_c := w(\scross)$, $w_0 := w(s_0)$, and $a := v_\infty / K_M = k_2 e_0 / K_M$. Define
\[
  M(t) := D(t) - w_c\,c(t) + a\,w_0\,\ctilde\,t.
\]
Then $M(0) = 0$, and for $t \in (0, \tcross)$,
\[
  M'(t) = -\alpha(z(t), s(t))\,D(t) + \bigl(w(s(t)) - w_c\bigr)\,c'(t) + a\,w_0\,\ctilde.
\]
For $t \in (0, \tcross)$, Theorem~\ref{thm:main}(c) gives $0 \le D(t) \le w_0 \ctilde$, while $z(t), s(t) > 0$ gives $\alpha(z(t), s(t)) = \frac{v_\infty K_M}{(K_M + z(t))(K_M + s(t))} < \frac{v_\infty}{K_M} = a$. Thus $\alpha(z(t), s(t))D(t) \le a w_0 \ctilde$. Also $s(t) \ge \scross \implies w(s(t)) \ge w_c$ and $c'(t) > 0$, so $(w(s(t)) - w_c)c'(t) \ge 0$. Hence $M'(t) \ge 0$ on $(0, \tcross)$, so $M(\tcross) \ge M(0) = 0$, i.e.,
\[
  D(\tcross) \ge w_c\,\ccross - a\,w_0\,\ctilde\,\tcross.
\]
Since $\ccross = g(\scross)$ and $w_0 \ctilde = s_0 \epsopt$, dividing by $w_0 \ctilde > 0$ yields~\eqref{eq:cross-lower}.

\emph{Step~2 (Linear substrate lower bound and logarithmic upper bound on $\tcross$).} Since $s(t) \le s_0$ and $c(t) \ge 0$, we have $s'(t) = -k_1 e_0 s(t) + (k_1 s(t) + k_{-1})c(t) \ge -k_1 e_0 s_0$, so
\begin{equation}\label{eq:s-lin}
  s(t) \ge s_0\bigl(1 - k_1 e_0 t\bigr) \qquad \text{for all } t \ge 0.
\end{equation}
In particular, $s(t) \ge s_0/2$ on $[0, T_0]$, where $T_0 := 1/(2 k_1 e_0)$.

Set $\gamma := k_{-1} + k_2 > 0$, $\beta := \frac{k_2 K_M s_0}{2(K_M + s_0)^3} > 0$, $C_1 := \frac{2\gamma (K_M + s_0)^2}{k_2 K_M} > 0$, and
\[
  t_* := \frac{1}{\gamma}\log\!\left(1 + \frac{C_1}{e_0}\right) = \frac{1}{\gamma}\log\!\left(1 + \frac{\gamma \ctilde}{\beta e_0^2}\right) > 0.
\]
We claim that whenever $t_* \le T_0$, one has $\tcross \le t_*$. Suppose for contradiction that $t_* < \tcross$, and consider $H(t) := e^{\gamma t}\bigl(L_c(t) - \beta e_0^2/\gamma\bigr)$ on $[0, t_*]$. For $x \in (0, t_*)$, we have $x < \tcross$ (so $L_c(x) < 0$ and $c'(x) > 0$) and $x < T_0$ (so $s_0/2 \le s(x) \le s_0$). By~\eqref{eq:fc-qss},
\[
  f_c(s(x), c(x)) + \gamma L_c(x) = -k_1 s(x)\,L_c(x) \ge 0.
\]
By~\eqref{eq:drift-id} and $w(s(x))c'(x) > 0$, we have $-f_s(s(x), c(x)) > -F(s(x)) = \frac{k_2 e_0 s(x)}{K_M + s(x)} \ge \frac{k_2 e_0 s_0}{2(K_M + s_0)}$ (using $s(x) \ge s_0/2$ and $s(x) \le s_0$), while $g'(s(x)) = \frac{K_M e_0}{(K_M + s(x))^2} \ge \frac{K_M e_0}{(K_M + s_0)^2}$. Multiplying gives $-g'(s(x))f_s(s(x), c(x)) \ge \beta e_0^2$. Hence, by~\eqref{eq:Lc-deriv},
\[
  H'(x) = e^{\gamma x}\Bigl(\bigl(f_c(s(x), c(x)) + \gamma L_c(x)\bigr) - g'(s(x))f_s(s(x), c(x)) - \beta e_0^2\Bigr) \ge 0.
\]
Therefore $H(t_*) \ge H(0) = -\ctilde - \beta e_0^2/\gamma$. On the other hand, since $L_c(t_*) < 0$ and $e^{\gamma t_*} = 1 + \gamma \ctilde / (\beta e_0^2)$,
\[
  H(t_*) < e^{\gamma t_*}\!\left(-\frac{\beta e_0^2}{\gamma}\right) = -\ctilde - \frac{\beta e_0^2}{\gamma},
\]
a contradiction. Thus $\tcross \le t_*$ whenever $t_* \le T_0$.

\emph{Step~3 (Explicit threshold $\bar{e}$ for~\eqref{eq:sharp}).} Fix $s_0, k_1, k_{-1}, k_2 > 0$ and $\eta < 1$. Set
\[
  A := \frac{2\sqrt{2 C_1}}{\gamma}, \qquad
  B := \left(2 k_1 + \frac{k_2}{K_M}\right) A, \qquad
  \bar{e} := \min\!\left\{C_1,\; \left(\frac{1}{2 k_1 A}\right)^2,\; \left(\frac{1 - \eta}{B}\right)^2\right\} > 0.
\]
Let $0 < e_0 < \bar{e}$. Because $e_0 < C_1$, we have $1 + C_1/e_0 \le 2C_1/e_0$; applying $\log u = 2\log\sqrt{u} \le 2(\sqrt{u} - 1) \le 2\sqrt{u}$ to $u = 1 + C_1/e_0$ gives
\[
  e_0 t_* \le \frac{2 e_0}{\gamma}\sqrt{\frac{2 C_1}{e_0}} = A\sqrt{e_0}.
\]
From $e_0 < (1/(2 k_1 A))^2$ we obtain $A\sqrt{e_0} < 1/(2 k_1)$, so $t_* \le A\sqrt{e_0}/e_0 < 1/(2 k_1 e_0) = T_0$. By Step~2, $\tcross \le t_*$, hence $e_0 \tcross \le A\sqrt{e_0}$. Setting $\delta := k_1 A\sqrt{e_0} \in (0, 1/2)$,~\eqref{eq:s-lin} gives $\scross \ge s_0(1 - \delta)$. Since $0 < \scross \le s_0$,
\[
  \frac{w(\scross)\,g(\scross)}{w(s_0)\,\ctilde}
  = \frac{\scross}{s_0} \cdot \frac{K_S + \scross}{K_S + s_0} \cdot \left(\frac{K_M + s_0}{K_M + \scross}\right)^2
  \ge (1 - \delta)(1 - \delta)\cdot 1 \ge 1 - 2\delta.
\]
Substituting this and $(v_\infty/K_M)\tcross = (k_2/K_M)(e_0 \tcross) \le (k_2/K_M) A\sqrt{e_0}$ into~\eqref{eq:cross-lower} gives
\[
  \frac{|z(\tcross) - s(\tcross)|}{s_0 \epsopt}
  \ge \frac{z(\tcross) - s(\tcross)}{s_0 \epsopt}
  \ge 1 - 2\delta - \frac{k_2}{K_M} A\sqrt{e_0}
  = 1 - B\sqrt{e_0} > \eta,
\]
where the final strict inequality holds because $e_0 < ((1 - \eta)/B)^2$.
\end{proof}

\section{Numerical sanity check}\label{sec:num}

As an independent numerical cross-check (not used in any proof or in Lean), we integrated~\eqref{eq:mm}--\eqref{eq:reduced} across $142$ parameter sets (using SciPy's \texttt{Radau}/\texttt{BDF} stiff solvers in $(s, c, D)$ coordinates to avoid subtractive cancellation in $D = z - s$, evaluating crossing quantities at the exact root-finding event $L_c(\tcross) = 0$): $23$ benchmark cases including the parameter sets of Figures~3, 6, and~7 of~\cite{esw2024}, $27$ extreme stiffness/ratio regimes ($K_S \in [10^{-10}, 10^{10}]$, $e_0/s_0 \in [10^{-8}, 10^3]$, with the two stiffest $K_S = 10^{10}$ slow tails continued on the exact reduced slow system), the $48$-point grid of Figure~5 of~\cite{esw2024} (integrated across the crossing core), and $44$ log-uniform random parameter sets. All $142$ runs satisfied every inequality in Theorem~\ref{thm:main} as well as the explicit crossing-time lower bound~\eqref{eq:cross-lower} of Theorem~\ref{thm:sharp} within solver tolerance, with $\max_t |D(t)|/(s_0\epsopt) \le 1$ throughout; $18$ additional sharpness runs ($e_0 \in \{10^{-1}, \dots, 10^{-6}\}$ across three parameter sets) confirmed~\eqref{eq:cross-lower} and the asymptotic approach~\eqref{eq:sharp}. Table~\ref{tab:sharp} reports six representative entries on the parameter sets $(s_0, k_1, k_{-1}, k_2) = (10, 2, 100, 1)$ (Figure~6 top of~\cite{esw2024}, $w(s_0) \approx 0.992$) and $(10, 2, 1, 100)$ (Figure~6 bottom of~\cite{esw2024}, $w(s_0) \approx 0.174$), computed directly in cancellation-free $(s_0 - s, L_c, D)$ coordinates and cross-checked between \texttt{Radau} and \texttt{DOP853} to $< 10^{-14}$.

\begin{table}[htbp]
\centering
\caption{Numerical illustration of Theorem~\ref{thm:sharp} as $e_0 \to 0^+$: $R := D(\tcross)/(s_0\epsopt)$ and explicit lower bound $\mathrm{LB} := w(\scross)g(\scross)/(w(s_0)\ctilde) - (v_\infty/K_M)\tcross$.}
\label{tab:sharp}
{\small
\begin{tabular}{@{}lccccc@{}}
\toprule
Parameter set $(s_0, k_1, k_{-1}, k_2)$ & $e_0$ & $\tcross$ & $\mathrm{LB}$ & $R$ & $1 - R$ \\
\midrule
$(10, 2, 100, 1)$ & $10^{-1}$ & $0.093976$ & $0.998315278$ & $0.998384563$ & $1.615 \times 10^{-3}$ \\
$(10, 2, 100, 1)$ & $10^{-3}$ & $0.132122$ & $0.999981853$ & $0.999982774$ & $1.723 \times 10^{-5}$ \\
$(10, 2, 100, 1)$ & $10^{-6}$ & $0.189212$ & $0.999999980$ & $0.999999981$ & $1.880 \times 10^{-8}$ \\
\midrule
$(10, 2, 1, 100)$ & $10^{-1}$ & $0.056070$ & $0.973501773$ & $0.984341053$ & $1.566 \times 10^{-2}$ \\
$(10, 2, 1, 100)$ & $10^{-3}$ & $0.094065$ & $0.999556950$ & $0.999737594$ & $2.624 \times 10^{-4}$ \\
$(10, 2, 1, 100)$ & $10^{-6}$ & $0.151152$ & $0.999999291$ & $0.999999580$ & $4.200 \times 10^{-7}$ \\
\bottomrule
\end{tabular}
}
\end{table}

\section{Lean formalization}\label{sec:lean}

\begin{sloppypar}
The proofs of Lemma~\ref{lem:barrier}, Lemma~\ref{lem:alg}, Theorem~\ref{thm:main}, and Theorem~\ref{thm:sharp} are formalized in Lean~4 with Mathlib~\cite{mathlib2020} (v4.36.0) in the self-contained module {\small\nolinkurl{Proofs/MMQSSAOpt.lean}} (2,022 lines, namespace \lean{MMQSSAOpt}), available at \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit {\small\texttt{42bfad26fdf9c51e1830f84e97bdca45f4cde183}}. The definitions of {\small\nolinkurl{Kinetics}}, {\small\nolinkurl{km}}, {\small\nolinkurl{ks}}, {\small\nolinkurl{vInfty}}, {\small\nolinkurl{epsSSl}}, {\small\nolinkurl{epsOpt}}, {\small\nolinkurl{qssManifold}}, {\small\nolinkurl{cTilde}}, {\small\nolinkurl{mmDriftS}}, {\small\nolinkurl{mmDriftC}}, {\small\nolinkurl{reducedDrift}}, {\small\nolinkurl{IsMMSolution}}, {\small\nolinkurl{IsReducedMMSolFrom}}, and {\small\nolinkurl{OptimalGlobalErrorConjecture}} reproduce the corresponding definitions in~\cite{fp2023} verbatim.

Table~\ref{tab:lean} lists the six top-level declarations checked in {\small\nolinkurl{Proofs/Check/MMQSSAOpt.lean}}; the module also proves Theorem~\ref{thm:main}(a)--(b) ({\small\nolinkurl{IsMMSolution.s_pos}}, {\small\nolinkurl{IsMMSolution.c_lt_e0}}, {\small\nolinkurl{IsMMSolution.s_strictAnti}}, and {\small\nolinkurl{existsUnique_crossingTime}}) and the strict right-hand inequality of~\eqref{eq:pre}--\eqref{eq:post} ({\small\nolinkurl{c_crossing_lt_cTilde}}, used in {\small\nolinkurl{Kinetics.abs_error_div_lt_epsOpt}}). As in~\cite{fp2023}, {\small\nolinkurl{OptimalGlobalErrorConjecture}} quantifies over solution pairs satisfying {\small\nolinkurl{IsMMSolution}} and {\small\nolinkurl{IsReducedMMSolFrom}}; global existence and uniqueness of such solutions are formalized upstream in {\small\nolinkurl{Defs.lean}} of~\cite{fp2023} ({\small\nolinkurl{Kinetics.existsUnique_mmSolution}} and {\small\nolinkurl{Kinetics.existsUnique_reducedMMSolFrom}}). All six checked declarations compile cleanly and depend only on the standard Lean axioms \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}, with no \lean{sorry} and no \lean{native\_decide}. The numerical table in Section~\ref{sec:num} is not formalized in Lean.
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Main declarations in namespace \lean{MMQSSAOpt} checked in {\small\nolinkurl{Proofs/Check/MMQSSAOpt.lean}}.}
\label{tab:lean}
{\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration \\
\midrule
Theorem~\ref{thm:main}(c) (pre-crossing two-sided error bound) & \lean{Kinetics.error\_bounds\_before\_crossing} \\
Theorem~\ref{thm:main}(d) (post-crossing two-sided error bound) & \lean{Kinetics.error\_bounds\_after\_crossing} \\
Theorem~\ref{thm:main}(e) (strict global error bound $|z-s|/s_0 < \epsopt$) & \lean{Kinetics.abs\_error\_div\_lt\_epsOpt} \\
Resolution of \lean{OptimalGlobalErrorConjecture} & \lean{optimalGlobalErrorConjecture\_true} \\
Theorem~\ref{thm:sharp}, eq.~\eqref{eq:cross-lower} (crossing-time lower bound) & \lean{Kinetics.crossing\_error\_lower\_bound} \\
Theorem~\ref{thm:sharp}, eq.~\eqref{eq:sharp} (asymptotic sharpness as $e_0 \to 0^+$) & \lean{sharpness\_epsOpt} \\
\bottomrule
\end{tabular}
}
\end{table}

\section*{Acknowledgments}
This note and its Lean~4 formalization were generated primarily with AI systems (Claude, Gemini, and other AI models) under the supervision of Yufeng Liu, who assumes responsibility for verification and release; no human author is claimed.


{\small
\begin{thebibliography}{10}

\bibitem{briggs1925}
G.~E.~Briggs and J.~B.~S.~Haldane,
\emph{A note on the kinetics of enzyme action},
Biochem.\ J.\ \textbf{19}(2) (1925), 338--339,
\nolinkurl{doi:10.1042/bj0190338}.

\bibitem{calder2008}
M.~S.~Calder and D.~Siegel,
\emph{Properties of the Michaelis--Menten mechanism in phase space},
J.\ Math.\ Anal.\ Appl.\ \textbf{339}(2) (2008), 1044--1064,
\nolinkurl{doi:10.1016/j.jmaa.2007.06.078}.

\bibitem{eilertsen2020}
J.~Eilertsen and S.~Schnell,
\emph{The quasi-steady-state approximations revisited: Timescales, small parameters, singularities, and normal forms in enzyme kinetics},
Math.\ Biosci.\ \textbf{325} (2020), 108339,
\nolinkurl{doi:10.1016/j.mbs.2020.108339}.

\bibitem{eilertsen2023}
J.~Eilertsen, S.~Schnell, and S.~Walcher,
\emph{Natural parameter conditions for singular perturbations of chemical and biochemical reaction networks},
Bull.\ Math.\ Biol.\ \textbf{85}(6) (2023), Art.~48,
\nolinkurl{doi:10.1007/s11538-023-01150-7}.

\bibitem{esw2024}
J.~Eilertsen, S.~Schnell, and S.~Walcher,
\emph{Rigorous estimates for the quasi-steady state approximation of the Michaelis--Menten reaction mechanism at low enzyme concentrations},
Nonlinear Anal.\ Real World Appl.\ \textbf{78} (2024), 104088,
\nolinkurl{doi:10.1016/j.nonrwa.2024.104088};
preprint \nolinkurl{arXiv:2305.12602v2}.

\bibitem{fenichel1979}
N.~Fenichel,
\emph{Geometric singular perturbation theory for ordinary differential equations},
J.\ Differential Equations \textbf{31}(1) (1979), 53--98,
\nolinkurl{doi:10.1016/0022-0396(79)90152-9}.

\bibitem{fp2023}
Google DeepMind,
\emph{formal-papers-2023}, formalization of \nolinkurl{arXiv:2305.12602} (modules \nolinkurl{Defs.lean} and \nolinkurl{SlowErrorAndEarlyQSS.lean}),
\nolinkurl{https://github.com/google-deepmind/formal-papers-2023}, commit \nolinkurl{b88130070ffb}, December~2026.

\bibitem{goeke2015}
A.~Goeke, S.~Walcher, and E.~Zerz,
\emph{Determining ``small parameters'' for quasi-steady state},
J.\ Differential Equations \textbf{259}(3) (2015), 1149--1180,
\nolinkurl{doi:10.1016/j.jde.2015.02.038}.

\bibitem{heineken1967}
F.~G.~Heineken, H.~M.~Tsuchiya, and R.~Aris,
\emph{On the mathematical status of the pseudo-steady state hypothesis of biochemical kinetics},
Math.\ Biosci.\ \textbf{1}(1) (1967), 95--113,
\nolinkurl{doi:10.1016/0025-5564(67)90029-6}.

\bibitem{mathlib2020}
The mathlib Community,
\emph{The Lean mathematical library},
in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)},
ACM, 2020, pp.\ 367--381,
\nolinkurl{doi:10.1145/3372885.3373824}.

\bibitem{michaelis1913}
L.~Michaelis and M.~L.~Menten,
\emph{Die Kinetik der Invertinwirkung},
Biochem.\ Z.\ \textbf{49} (1913), 333--369.

\bibitem{noethen2007}
L.~Noethen and S.~Walcher,
\emph{Quasi-steady state in the Michaelis--Menten system},
Nonlinear Anal.\ Real World Appl.\ \textbf{8}(5) (2007), 1512--1535,
\nolinkurl{doi:10.1016/j.nonrwa.2006.08.004}.

\bibitem{noethen2009}
L.~Noethen and S.~Walcher,
\emph{Quasi-steady state and nearly invariant sets},
SIAM J.\ Appl.\ Math.\ \textbf{70}(4) (2009), 1341--1363,
\nolinkurl{doi:10.1137/090758180}.

\bibitem{noethen2011}
L.~Noethen and S.~Walcher,
\emph{Tikhonov's theorem and quasi-steady state},
Discrete Contin.\ Dyn.\ Syst.\ Ser.\ B \textbf{16}(3) (2011), 945--961,
\nolinkurl{doi:10.3934/dcdsb.2011.16.945}.

\bibitem{schnell2000}
S.~Schnell and P.~K.~Maini,
\emph{Enzyme kinetics at high enzyme concentration},
Bull.\ Math.\ Biol.\ \textbf{62}(3) (2000), 483--499,
\nolinkurl{doi:10.1006/bulm.1999.0163}.

\bibitem{segel1988}
L.~A.~Segel,
\emph{On the validity of the steady state assumption of enzyme kinetics},
Bull.\ Math.\ Biol.\ \textbf{50}(6) (1988), 579--593,
\nolinkurl{doi:10.1016/s0092-8240(88)80057-0}.

\bibitem{segel1989}
L.~A.~Segel and M.~Slemrod,
\emph{The quasi-steady-state assumption: a case study in perturbation},
SIAM Rev.\ \textbf{31}(3) (1989), 446--477,
\nolinkurl{doi:10.1137/1031091}.

\bibitem{srivastava2025}
K.~Srivastava, J.~Eilertsen, V.~Booth, and S.~Schnell,
\emph{Accuracy versus predominance: reassessing the validity of the quasi-steady-state approximation},
Bull.\ Math.\ Biol.\ \textbf{87}(6) (2025), Art.~73,
\nolinkurl{doi:10.1007/s11538-025-01451-z}.

\end{thebibliography}
}
\end{document}